\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.7cm]{geometry}
\usepackage{amsmath,amssymb,booktabs,tikz}
\usepackage[hidelinks]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\title[Areas shared by exactly $k$ Pythagorean triangles]{Areas shared by exactly $k$ Pythagorean triangles}
\author{Vamshi Jandhyala}
\date{23 December 2026. Preprint v2 (v1: 22 December 2026); not peer reviewed}

\begin{document}

\begin{abstract}
For every $k\ge0$ there are infinitely many positive integers that are the area of exactly $k$ right triangles with integer sides. Fermat claimed in 1643 that one can find as many such triangles with a common area as one pleases; the point here is to hit each count exactly. Let $Q=(25/4,-35/8)$ on the congruent-number curve $y^2=x^3-36x$, and let $e_n$ be half the square root of the denominator of $x(nQ)$. Then the number of integer right triangles of area $6e_n^2$ is exactly $\tau(n)$, the number of divisors of $n$; in particular, for $k\ge1$, $6e_{2^{k-1}}^2$ is the area of exactly $k$ of them. The proof combines the halving criterion of $2$-descent, the divisibility properties of elliptic divisibility sequences, and the primitive divisor theorem of Everest, McLaren and Ward. The same holds for integer triangles with a $120^\circ$ angle, on the curve $y^2=x(x+5)(x-15)$; there the primitive divisors come from an explicit form of the Everest--McLaren--Ward argument for this curve.
\end{abstract}

\maketitle

\section{Introduction}

The triangles with sides $(20,21,29)$ and $(12,35,37)$ both have area $210$, and $840$ is the area of three: $(40,42,58)$, $(24,70,74)$ and $(15,112,113)$. Writing to Mersenne in 1643, Fermat claimed that one can find as many right triangles with integer sides and a common area as one pleases \cite[Vol.~II, p.~173]{dickson}. For a positive integer $N$ let $T(N)$ be the number of right triangles with positive integer sides and area $N$, the two legs unordered and the triangle not necessarily primitive (OEIS A177063 \cite{oeis}). Fermat's claim is that $T$ is unbounded.

This paper asks for more: is every value of $T$ attained exactly? Lists of areas with exactly one, two and three triangles have been computed (Rold\'an gives the first terms of all three \cite{roldan}, and OEIS A177021 lists those with exactly three), and the least area shared by $k$ triangles is known for $k\le8$ (A055193). None of this says that a given count $k$ occurs at all for large $k$. The constructions that prove Fermat's claim scale several rational triangles of the same area to a common denominator, and the scaling can produce extra triangles that nobody asked for.

\begin{theorem}\label{thm:main}
For every integer $k\ge0$ there are infinitely many positive integers $N$ with $T(N)=k$.
\end{theorem}

For $k=0$ this is the classical fact that every such area is a multiple of $6$: a triangle of area $N$ is $(d(m^2-n^2),2dmn,d(m^2+n^2))$ with $m>n>0$ coprime and of opposite parity, so $N=d^2mn(m-n)(m+n)$, and $mn(m-n)(m+n)$ is even and divisible by $3$ (if $3\nmid mn$ then $3\mid m^2-n^2$). For $k\ge2$ the theorem follows from an exact formula, and for $k=1$ from a corollary of it.

\begin{theorem}\label{thm:formula}
On $E\colon y^2=x^3-36x$ let $Q=(25/4,-35/8)$, write $x(nQ)=A_n/D_n^2$ in lowest terms with $D_n>0$, and put $e_n=D_n/2$, which is an integer. Then for every $n\ge1$
\[
T(6e_n^2)=\tau(n),
\]
the number of positive divisors of $n$.
\end{theorem}

Here is the case $n=2$. The point $Q$ gives the triangle $(3,4,5)$ of area $6$, and $2Q=(1442401/19600,\dots)$ gives the rational triangle $(7/10,\,120/7,\,1201/70)$, also of area $6$. Its denominators force a scaling by $e_2=70$, and
\[
6\cdot70^2=29400
\]
is the area of $(210,280,350)$ and of $(49,1200,1201)$, and of no other integer right triangle; $\tau(2)=2$. This example is not new: $29400$ appears in Rold\'an's list of areas shared by exactly two triangles \cite{roldan}, and in OEIS A009127 of areas shared by more than one \cite{oeis}. Theorem~\ref{thm:formula} explains it: the triangles of area $6e_n^2$ are the multiples $mQ$ with $m\mid n$, scaled.

For $k\ge2$, taking $n=p^{k-1}$ for primes $p$ gives $T(6e_n^2)=k$, and different $n$ give different $e_n$ (Lemma~\ref{lem:primitive} below). For $k=1$ the areas $6\cdot4^r$, $r\ge0$, all work (Corollary~\ref{cor}). So Theorem~\ref{thm:main} follows for $k\ge1$. The smallest prime-power choice, $n=2^{k-1}$, gives $N=6$, $29400$ and $6\cdot241717895860^2$ for $k=1,2,3$; the least areas with $k$ triangles are much smaller ($6$, $210$, $840$). Section~\ref{sec:120} proves the same for integer triangles with a $120^\circ$ angle (Theorem~\ref{thm:120}).

\subsection*{The idea}
A rational right triangle of area $6$ is a pair $\{R,-R\}$ of nonzero points of $E$, each twice another rational point (Section~\ref{sec:points}), and those points are exactly the multiples $mQ$ (Section~\ref{sec:group}). An integer triangle of area $6M^2$, divided by $M$, is a rational triangle of area $6$, so $T(6M^2)$ counts the $m\ge1$ for which the triangle of $mQ$ becomes integral after scaling by $M$; that happens exactly when $e_m\mid M$ (Section~\ref{sec:scale}). For $M=e_n$ the question becomes: for which $m$ does $e_m$ divide $e_n$? Divisibility sequences answer it. If $m\mid n$ then $e_m\mid e_n$. Conversely the denominator of $mQ$ has a prime factor that no earlier denominator has, a primitive divisor, and that prime divides the denominator of $nQ$ only when $m\mid n$ (Section~\ref{sec:div}). So the triangles of area $6e_n^2$ correspond to the divisors of $n$ (Figure~\ref{fig:lattice}).

\subsection*{Related work}
The analogous exact count for primitive Pythagorean triangles with a prescribed semiperimeter is due to Gordon \cite{gordon}. F\"assler \cite{fassler} studies how often invariants of Pythagorean triples, among them the area, are shared. Chan \cite{chan} gives four primitive integer right triangles of area $6r^2$, $(3,4,5)$, $(49,1200,1201)$, $(2896804,7216803,7776485)$ and one more, and generates them from multiples of a point on the congruent-number curve; she does not give a general exact multiplicity formula. The ingredients we use are known: the correspondence between triangles of area $6$ and points of $E$ (classical; see Koblitz \cite[Ch.~I, \S9]{koblitz}), the rank, torsion and generator of $E$ (computed, for instance, in Booher's notes \cite{booher}; our proof of Lemma~\ref{lem:group} gives a short bounded-component argument for the generator, given the rank and torsion), the halving criterion \cite[Corollary~2]{hh}, the divisibility properties of elliptic divisibility sequences \cite[Lemmas~4 and~5]{ss}, and the primitive divisor theorem of Everest, McLaren and Ward \cite[Theorem~2.2]{emw}. The equivalence between divisibility of denominators and divisibility of indices, given primitive divisors, was used before by Shlapentokh in work on Hilbert's tenth problem \cite[\S2, (2.1)]{shlapentokh}. What is new is its use to count triangles exactly, with the exceptional indices removed, and, for the triangles with a $120^\circ$ angle in Section~\ref{sec:120}, an explicit primitive divisor bound for one curve.

\section{Triangles of area 6 are halvable points}\label{sec:points}

\begin{lemma}\label{lem:points}
Unordered rational right triangles $\{a,b\},c$ with $a,b,c>0$ and area $ab/2=6$ correspond one to one to pairs $\{R,-R\}$ with $R\in 2E(\Q)$, $R\ne O$. The triangle of $R$ has $c=2\sqrt{x(R)}$ and $a+b=2\sqrt{x(R)+6}$, $|a-b|=2\sqrt{x(R)-6}$.
\end{lemma}

\begin{proof}
Given such a triangle, put $x=(c/2)^2$ and $y=c(b^2-a^2)/8$. Since $a^2+b^2=c^2$ and $ab=12$,
\[
x-6=\Bigl(\frac{a-b}2\Bigr)^2,\qquad x+6=\Bigl(\frac{a+b}2\Bigr)^2,
\]
and so $x^3-36x=x(x-6)(x+6)=\bigl(c(a-b)(a+b)/8\bigr)^2=y^2$: the point $(x,y)$ lies on $E$, and $x$, $x-6$, $x+6$ are rational squares. Conversely, if $R\ne O$ has $x(R)$, $x(R)\pm6$ all rational squares, then $c=2\sqrt{x}$, $a,b=\sqrt{x+6}\pm\sqrt{x-6}$ (taking non-negative roots) have $a^2+b^2=4x=c^2$ and $ab=(x+6)-(x-6)=12$; and $a>0$ because $x-6<x+6$. Swapping $a$ and $b$ changes the sign of $y$, so the triangle determines the pair $\{R,-R\}$, and the two constructions are inverse. The correspondence is classical \cite[Ch.~I, \S9]{koblitz}. Finally, for $E\colon y^2=(x-0)(x-6)(x+6)$ a rational point $R$ lies in $2E(\Q)$ exactly when $x(R)$, $x(R)-6$ and $x(R)+6$ are all rational squares \cite[Corollary~2]{hh}, \cite[Ch.~I, \S9, Prop.~20]{koblitz}.
\end{proof}

\section{The group of rational points}\label{sec:group}

\begin{lemma}\label{lem:group}
$E(\Q)=\Z P\oplus E[2]$ with $P=(-3,9)$ and $E[2]=\{O,(0,0),(6,0),(-6,0)\}$. Hence $2E(\Q)=\Z Q$, where $Q=2P=(25/4,-35/8)$.
\end{lemma}

\begin{proof}
The curve has conductor $576$, rational torsion $E[2]\cong(\Z/2)^2$ and rank exactly $1$; the certificate in \texttt{verify/} confirms these with PARI/GP (the rank from a $2$-descent upper bound equal to the lower bound $1$ given by $P$). Let $G$ generate $E(\Q)$ modulo torsion, and write $P=dG+T$ with $d>0$ and $T\in E[2]$.

If $d$ were even, $P-T=2\bigl((d/2)G\bigr)$ would be a double, so $x(P-T)$ would be a rational square by Lemma~\ref{lem:points}'s criterion. But $x(P-T)$ is $-3$, $12$, $-2$ or $18$ for the four choices of $T$, and none is a square. So $d$ is odd. Put $R=G+T$; then $dR=dG+T=P$, because $dT=T$. The denominator of $x(R)$ divides that of $x(dR)=x(P)=-3$ (divisibility of denominators along multiples \cite[Lemma~5]{ss}), so $R$ is an integral point. The real points of $E$ form two components, and $P$ lies on the bounded one, where $-6\le x\le0$. The unbounded component is a subgroup, so if $R$ lay on it so would $dR=P$; hence $R$ lies on the bounded component and $x(R)\in\{-6,\dots,0\}$. Among these integers $x^3-36x$ is a square only for $x=-6,-3,-2,0$; the values $-6$ and $0$ give torsion points, and $R$ has infinite order. So $R$ is $\pm(-3,9)=\pm P$ or $\pm(-2,8)$, and $(-2,-8)=P+(6,0)$. In every case $G=R-T\equiv\pm P$ modulo torsion, so $P\equiv\pm dP$ modulo torsion and $d=1$. Thus $E(\Q)=\Z P\oplus E[2]$, and $2E(\Q)=\Z\cdot2P=\Z Q$.
\end{proof}

By Lemmas~\ref{lem:points} and~\ref{lem:group}, the rational triangles of area $6$ are $\Delta_m$, the triangle of $mQ$, for $m=1,2,3,\dots$, and different $m$ give different triangles, since $mQ=\pm m'Q$ forces $m=m'$.

\section{Scaling to integer sides}\label{sec:scale}

For a rational triangle $\Delta$ the positive integers $M$ for which $M\Delta$ has integer sides are the positive multiples of the least one. Call the least one $s(\Delta)$.

\begin{lemma}\label{lem:scale}
Every $D_m$ is even, and $s(\Delta_m)=D_m/2=e_m$. Consequently $T(6M^2)=\#\{m\ge1:\ e_m\mid M\}$ for every $M\ge1$.
\end{lemma}

\begin{proof}
Write $x(mQ)=A/D^2$ in lowest terms. By Lemma~\ref{lem:points}, $A=\alpha^2$ and $A\pm6D^2=\beta_\pm^2$ with non-negative integers $\alpha$, $\beta_\pm$, and the sides of $\Delta_m$ are $c=2\alpha/D$ and $a,b=(\beta_+\pm\beta_-)/D$. First, $D$ is even: $D_1=2$, and $D_1\mid D_m$ by divisibility of denominators along multiples \cite[Lemma~5]{ss}. If $M\Delta_m$ is integral, then $D\mid 2M\alpha$, and $\gcd(\alpha,D)=1$, so $D\mid 2M$ and $D/2\mid M$. Conversely $M=D/2$ works: $Mc=\alpha$, and $Ma,Mb=(\beta_+\pm\beta_-)/2$ are integers because $\beta_+^2-\beta_-^2=12D^2$ is even, so $\beta_+$ and $\beta_-$ have the same parity. Hence $s(\Delta_m)=D/2$.

An integer right triangle of area $6M^2$, divided by $M$, is a rational triangle of area $6$, that is, some $\Delta_m$; and $M\Delta_m$ has integer sides exactly when $s(\Delta_m)=e_m$ divides $M$. Different $m$ give different triangles, which proves the count.
\end{proof}

In words: an area of the form $6M^2$ is shared by one integer triangle for each $m$ whose scaling factor $e_m$ divides $M$.

\section{Divisibility and primitive divisors}\label{sec:div}

The model $y^2=x^3-36x$ is a global minimal model (PARI's \texttt{ellglobalred} returns the identity change of variables), so $(D_n)$ is the minimal elliptic divisibility sequence of $Q$ in the sense of Silverman and Stange \cite{ss}. We use two of its properties.

\begin{lemma}[{\cite[Lemmas~4 and~5]{ss}}]\label{lem:ss}
\textup{(a)} If $m\mid n$ then $D_m\mid D_n$.
\textup{(b)} For a prime $p$, the set of $n\ge1$ with $p\mid D_n$ consists of the positive multiples of the least such $n$ (if there is one).
\end{lemma}

Part (b) says that $p\mid D_n$ exactly when $nQ$ reduces to the identity modulo $p$; the integers $n$ with this property form a subgroup of $\Z$, and the indices in (b) are its positive elements. A prime $p$ is a \emph{primitive divisor} of $D_m$ if $p\mid D_m$ and $p\nmid D_j$ for all $j<m$.

\begin{lemma}\label{lem:primitive}
For every $m\ge2$, $D_m$ has a primitive prime divisor $p_m$, and $p_m$ is odd.
\end{lemma}

\begin{proof}
Write $x(jP)=A'_j/B_j$ in lowest terms; since $x(2jP)=x(jQ)$, $B_{2j}=D_j^2$. Everest, McLaren and Ward prove that for $y^2=x^3-T^2x$ with $T>0$ square-free and $P$ of infinite order, $B_{2j}$ has a primitive divisor for every $2j>10$ \cite[Theorem~2.2]{emw} (their $Z_e\le10$). Apply it with $T=6$: for $m\ge6$ a primitive prime of $B_{2m}$ divides $D_m$ and none of $B_2,B_4,\dots,B_{2m-2}$, that is, none of $D_1,\dots,D_{m-1}$. For $m=2,3,4,5$ the primes $5$, $3$, $1151$, $13$ are primitive divisors of $D_m$; the certificate checks them, and checks directly that every $D_m$ with $2\le m\le60$ has a primitive divisor. A primitive prime is odd because $2\mid D_1$.
\end{proof}

Ingram's sharper theorem \cite{ingram}, restated by Voutier and Yabuta \cite[Theorem~1.2]{vy}, would give primitive divisors for every even index greater than $2$ and make the four computations unnecessary. We do not rely on it. Verzobio \cite{verzobio} found and corrected an error in the proof of Lemma~5.1 of Voutier and Yabuta \cite{vy}, and notes that the same mistake seems to affect the proof of Lemma~7 of Ingram \cite{ingram}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.3cm,y=1.35cm,every node/.style={font=\small}]
\node[draw,circle,fill=black!12,inner sep=2pt] (1) at (0,0) {$1$};
\node[draw,circle,fill=black!12,inner sep=2pt] (2) at (-1,1) {$2$};
\node[draw,circle,fill=black!12,inner sep=2pt] (3) at (1,1) {$3$};
\node[draw,circle,fill=black!12,inner sep=2pt] (6) at (0,2) {$6$};
\node[draw,circle,dashed,inner sep=2pt] (4) at (-2.2,2) {$4$};
\node[draw,circle,dashed,inner sep=2pt] (5) at (2.4,-0.2) {$5$};
\draw (1)--(2)--(6)--(3)--(1);
\draw[dashed,gray] (2)--(4); \draw[dashed,gray] (1)--(5);
\node[below=2pt] at (1.south) {$e_1=1$};
\node[left=2pt] at (2.west) {$e_2=70$};
\node[right=2pt] at (3.east) {$e_3=1319901$};
\node[above=2pt] at (6.north) {$e_6$, area $6e_6^2$};
\node[above=2pt,gray] at (4.north) {$p_4=1151\nmid e_6$};
\node[below=2pt,gray] at (5.south) {$p_5=13\nmid e_6$};
\end{tikzpicture}
\caption{The triangles of area $6e_6^2$. Each $m\le6$ is a node; the shaded nodes are the divisors of $6$, and $e_m\mid e_6$ for exactly these (Section~\ref{sec:div}), so $T(6e_6^2)=\tau(6)=4$. For $m=4$ and $m=5$ a primitive prime of $D_m$ does not divide $e_6$, so their triangles are not scaled to integers.}\label{fig:lattice}
\end{figure}

\section{Proof of Theorem~\ref{thm:formula}}\label{sec:proof}

By Lemma~\ref{lem:scale}, $T(6e_n^2)$ is the number of $m\ge1$ with $e_m\mid e_n$. We show that $e_m\mid e_n$ exactly when $m\mid n$. If $m\mid n$, then $D_m\mid D_n$ by Lemma~\ref{lem:ss}(a), so $e_m\mid e_n$. Conversely let $e_m\mid e_n$; then $D_m=2e_m$ divides $D_n=2e_n$. For $m=1$ there is nothing to prove. For $m\ge2$ take the primitive prime $p_m$ of Lemma~\ref{lem:primitive}. It divides $D_m$, hence $D_n$, and the least index $j$ with $p_m\mid D_j$ is $m$ itself, by primitivity. By Lemma~\ref{lem:ss}(b), $m\mid n$. So the $m$ counted are the divisors of $n$, and $T(6e_n^2)=\tau(n)$. \qed

\begin{corollary}\label{cor}
For $k\ge2$ and every prime $p$, $T(6e_{p^{k-1}}^2)=k$, and these areas are distinct for distinct $p$. For every $r\ge0$, $T(6\cdot4^r)=1$. The areas $6e_{2^{k-1}}^2$ for $k=1,2,3$ are $6$, $29400$ and $350565247073914830837600$.
\end{corollary}

\begin{proof}
The first statement is Theorem~\ref{thm:formula} with $\tau(p^{k-1})=k$; distinct $n$ give distinct $D_n$, since $D_n$ has a primitive prime for $n\ge2$ (Lemma~\ref{lem:primitive}). For the second, $T(6(2^r)^2)$ counts the $m$ with $e_m\mid2^r$ (Lemma~\ref{lem:scale}). For $m\ge2$ the odd primitive prime $p_m$ divides $D_m=2e_m$, hence $e_m$, so $e_m\nmid2^r$; and $e_1=1$. So exactly one triangle has area $6\cdot4^r$, namely $2^r(3,4,5)$.
\end{proof}

\begin{remark}
The proof never needs the prime $2$ in Lemma~\ref{lem:ss}(b), since primitive primes are odd, and it does not need the stronger identity $\gcd(D_m,D_n)=D_{\gcd(m,n)}$ \cite[Lemma~3.2]{emw}. The only computations specific to the area $6$ are the generator of Lemma~\ref{lem:group}, the evenness of $D_1$ and the four primitive primes for $m\le5$.
\end{remark}

\section{Triangles with a $120^\circ$ angle}\label{sec:120}

The same method counts integer triangles with a $120^\circ$ angle. Such a triangle has sides $a,b$ around the angle and $c$ opposite it with $c^2=a^2+ab+b^2$, for example $(3,5,7)$ and $(5,16,19)$, and its area is $\tfrac{\sqrt3}{4}ab$. Stoll \cite{stoll} observed that $z^2=x^4+5x^2y^2+25y^4$, whose Jacobian is the curve $E'$ below, has rank $1$, and so obtained infinitely many such triangles with $ab$ of squarefree part $5$, among them $(5,16,19)$ and $(53361,115520,149521)$; the latter has $ab=20\cdot17556^2$, the case $n=2$ of Theorem~\ref{thm:120}. The point here is again the exact count. For a positive integer $K$ let $T_{120}(K)$ be the number of unordered pairs $\{a,b\}$ of positive integers with $ab=K$ and $a^2+ab+b^2$ a square, that is, the number of such triangles of area $\tfrac{\sqrt3}{4}K$. The least $K$ with $T_{120}(K)=1,2,3$ are $15$, $504$ and $50400$ (direct search).

\begin{theorem}\label{thm:120}
On $E'\colon y^2=x(x+5)(x-15)$ let $P'=(-1,8)$ and $Q'=2P'=(361/16,\,4389/64)$, write $x(nQ')=A_n'/D_n'^2$ in lowest terms with $D_n'>0$, and put $e_n'=D_n'/2$. Then $T_{120}(20e_n'^2)=\tau(n)$ for every $n\ge1$. Consequently, for every $k\ge0$ there are infinitely many $K$ with $T_{120}(K)=k$.
\end{theorem}

The point $Q'$ is the rational triangle $(5/2,8,19/2)$, with $ab=20$, and $e_1'=2$ scales it to $(5,16,19)$. The proof follows Sections~\ref{sec:points}--\ref{sec:div} step by step. Only the primitive divisors need a new argument, because the theorem of Everest, McLaren and Ward used in Lemma~\ref{lem:primitive} is stated for the curves $y^2=x^3-T^2x$.

\emph{Triangles and points.} Rational triangles with a $120^\circ$ angle and $ab=20$ correspond to pairs $\{R,-R\}$ with $R\in2E'(\Q)$, $R\ne O$, through
\[
x(R)=\Bigl(\frac c2\Bigr)^2,\qquad x(R)+5=\Bigl(\frac{a+b}2\Bigr)^2,\qquad x(R)-15=\Bigl(\frac{a-b}2\Bigr)^2,
\]
since $(a+b)^2=c^2+ab$ and $(a-b)^2=c^2-3ab$. The converse and the halving criterion are as in Lemma~\ref{lem:points}, with $a,b=\sqrt{x+5}\pm\sqrt{x-15}$. The corresponding existence statement is Fujiwara's theorem for $\theta=2\pi/3$ and $n=5$ \cite{fujiwara}, which relates $\theta$-congruent numbers to points of order greater than $2$, as stated by Kan \cite{kan}; the bijection with pairs $\{R,-R\}$ of halvable points needs, in addition, the halving argument of Lemma~\ref{lem:points}.

\emph{The group.} $E'$ has conductor $1200$, $E'(\Q)_{\rm tors}=E'[2]$ and rank $1$ (the certificate confirms these; the rank is the $2$-descent upper bound, equal to the lower bound given by $P'$). The argument of Lemma~\ref{lem:group} shows $E'(\Q)=\Z P'\oplus E'[2]$: the four values $x(P'-T)$, $T\in E'[2]$, are $-1$, $75$, $20$ and $-15/4$, none a square, and on the bounded real component $-5\le x\le0$ the only integers with $x^3-10x^2-75x$ a square are $-5$, $-1$ and $0$. Hence $2E'(\Q)=\Z Q'$.

\emph{Scaling.} $D_1'=4$, so every $D_m'$ is even, and the argument of Lemma~\ref{lem:scale} gives $s(\Delta_m')=e_m'$ for the triangle $\Delta_m'$ of $mQ'$ and $T_{120}(20M^2)=\#\{m\ge1:e_m'\mid M\}$.

\emph{Divisibility.} The model $y^2=(x+3)(x+8)(x-12)$, obtained by $x\mapsto x-3$, is a global minimal model of $E'$; the change of variables does not alter denominators, so Lemma~\ref{lem:ss} applies to $(D_n')$. Write $P''=(-4,8)$ for $P'$ on this model and $B_n$ for the denominator of $x(nP'')$, so that $B_{2m}=D_m'^2$, $B_1=1$ and $B_2=16$.

\begin{lemma}\label{lem:prim120}
For every $m\ge6$, $B_{2m}$ has a prime divisor that divides no $B_j$ with $j<2m$. For $m=2,3,4,5$ the primes $3$, $13$, $61$, $5$ are primitive divisors of $D_m'$. Hence every $D_m'$ with $m\ge2$ has an odd primitive prime divisor.
\end{lemma}

\begin{proof}
We follow the even-index argument of Everest, McLaren and Ward \cite[Section~3]{emw}, with constants for this curve. Throughout, $\hat h$ is the canonical height normalised so that $\hat h(R)=\lim h(x(nR))/n^2$, where $h(a/b)=\log\max\{|a|,|b|\}$.

(a) If a prime $q$ divides $B_k$ then $\operatorname{ord}_q B_{kl}=\operatorname{ord}_q B_k+2\operatorname{ord}_q l$. This follows from the formal logarithm \cite[Ch.~IV, Theorem~6.4]{aec}, which applies when the formal parameter $z(kP'')$ has $q$-adic valuation greater than $1/(q-1)$. For $q\ge3$ the valuation is at least $1$. For $q=2$, since $B_1=1$ and $B_2=16$, the prime $2$ divides $B_k$ only for even $k$, and then $\operatorname{ord}_2 z(kP'')\ge\operatorname{ord}_2 z(2P'')=2$.

(b) By (a) and Lemma~\ref{lem:ss}(b), as in \cite[Lemma~3.3]{emw}: if $B_n$ has no primitive divisor then $B_n\mid\prod_{p\mid n}p^2B_{n/p}$, so
\[
\log B_n\le\eta(n)+\sum_{p\mid n}\log B_{n/p},\qquad \eta(n)=2\sum_{p\mid n}\log p .
\]

(c) Silverman's bound on the difference of heights \cite{silverman90}, with Bremner's constant, in the form of \cite[Proposition~3.5.1]{cremona}, gives on the minimal model
\[
\hat h(R)-c_{\rm low}\le h(x(R))\le\hat h(R)+c_{\rm up}\qquad(R\ne O),
\]
with $\mu=\tfrac16\bigl(\log|\Delta|+\log j\bigr)+\log2=4.97135\ldots$, $c_{\rm up}=\tfrac1{12}h(j)+\mu+1.922<7.7657$ and $c_{\rm low}=\mu+2.14<7.1114$; here $\Delta=2^8\,3^2\,5^6$, $j=35152/9$ and $b_2=-4$. Applied to $1024P''$, whose $x$-coordinate has a numerator of $2264575$ bits, this gives $1.4969<\hat h(P'')<1.4971$. The certificate bounds every logarithm here by exact rational arithmetic.

(d) Upper bound. Since $\log B_k\le h(x(kP''))\le k^2\hat h(P'')+c_{\rm up}$, (b) gives, when $B_n$ has no primitive divisor,
\[
\log B_n\le\eta(n)+n^2\rho(n)\hat h(P'')+\omega(n)c_{\rm up},\qquad \rho(n)=\sum_{p\mid n}p^{-2},
\]
with $\omega(n)$ the number of prime factors of $n$.

(e) Lower bound for even $n=2m$. Write $x(mP'')=A/B$ in lowest terms. The duplication formula is $x(2R)=F(x)/G(x)$ with $F=x^4+216x^2+2304x+10512$ and $G=4(x+3)(x+8)(x-12)$, so $x(2mP'')=F(A,B)/(B\,G(A,B))$ in homogeneous form. Here $\gcd(F(A,B),B)=\gcd(A^4,B)=1$, and $\gcd(F(A,B),G(A,B))$ divides the resultant $\operatorname{Res}(F,G)=2^{16}3^45^{12}$. Hence
\[
B_{2m}\ge\frac{4B\,|A+3B|\,|A+8B|\,|A-12B|}{2^{16}3^45^{12}} .
\]
Let $M=\max\{|A|,B\}$. At most one of the four integers $B$, $A+3B$, $A+8B$, $A-12B$ has absolute value below $M/13$: if $B$ and $A-eB$ both did, then $|A|<(1+|e|)M/13\le M$ and $B<M$; if $A-e_iB$ and $A-e_jB$ both did, then $B<2M/(13|e_i-e_j|)$ and $|A|<(1+2|e_i|/|e_i-e_j|)M/13\le 4.2M/13$. None of them is $0$, since $mP''$ is not a point of order $2$, so the product is at least $(M/13)^3$, and
\[
\log B_{2m}\ge 3h(x(mP''))-C,\qquad C=3\log13-\log4+\log\bigl(2^{16}3^45^{12}\bigr),
\]
so $\log B_{2m}\ge 3m^2\hat h(P'')-3c_{\rm low}-C$, where $3c_{\rm low}+C<62.45$.

(f) If $B_{2m}$ has no primitive divisor, (d) and (e) give
\[
3m^2\hat h(P'')-62.45\le\eta(2m)+4m^2\rho(2m)\hat h(P'')+\omega(2m)c_{\rm up}.
\]
Since $\rho(2m)<3/4$, the inequality is hardest to exclude at the lower end of the interval for $\hat h(P'')$; the certificate checks, in exact rational arithmetic, that it fails with $\hat h(P'')$ replaced by $1.4969$ for every $6\le m\le10^4$. For larger $m$, $\rho(n)<0.4523$ for every $n$, so $(3-4\rho)\hat h(P'')>1.78$, while $\eta(n)\le2\log n$ and $\omega(n)\le\log n/\log2$; and $1.78m^2>62.45+(2+7.77/\log2)\log(2m)$ for all $m\ge8$. So $B_{2m}$ has a primitive divisor for every $m\ge6$, and since $D_j'^2=B_{2j}$ it divides no $D_j'$ with $j<m$. The four small cases are computed. A primitive prime of $D_m'$, $m\ge2$, is odd because $2\mid D_1'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:120}]
With Lemma~\ref{lem:prim120} in place of Lemma~\ref{lem:primitive}, the proof in Section~\ref{sec:proof} gives $e_m'\mid e_n'$ exactly when $m\mid n$, so $T_{120}(20e_n'^2)=\tau(n)$. For $k\ge2$ take $n=p^{k-1}$, $p$ prime; different $n$ give different $D_n'$. For $k=1$, $T_{120}(20\cdot4^r)$ counts the $m$ with $e_m'\mid2^r$; the odd primitive prime of $D_m'$ divides $e_m'$ for $m\ge2$, and $e_1'=2$, so $T_{120}(20\cdot4^r)=1$ for every $r\ge1$, the triangle being $2^{r-1}(5,16,19)$. For $k=0$ take $K$ prime: the only pair is $\{1,K\}$, and $K^2<K^2+K+1<(K+1)^2$.
\end{proof}

For $n=2$ the formula gives $K=20\cdot17556^2$, shared by the scaled triangles of $Q'$ and $2Q'$, and by no others. As for right triangles, these values are far from the least ones.

\section*{Verification}
The folder \texttt{verify/} contains four programs, two for Theorem~\ref{thm:formula} and two for Theorem~\ref{thm:120}; the two of each pair share no code, and each prints \texttt{ALL CHECKS PASSED} as its last line on success. The authoritative test is \texttt{sh check.sh}, which runs all four and also fails on any error diagnostic from GP, since \texttt{gp} can exit with status $0$ after a syntax error. The first, \texttt{certificate.gp} (PARI/GP), checks that the model is minimal with conductor $576$, torsion $(\Z/2)^2$ and rank bounds $[1,1]$; the facts used in the proof of Lemma~\ref{lem:group} ($x(P-T)$, the integral points with $-6\le x\le0$, and $P+(6,0)=(-2,-8)$); that $x(mQ)=x(2mP)$ and $D_m$ is even for $m\le60$; the primitive divisors for $2\le m\le60$ and the primes $5,3,1151,13$; Lemma~\ref{lem:ss}(b) for the primitive parts of $D_m$, $m\le30$, against $D_n$, $n\le60$; and $e_m\mid e_n\iff m\mid n$ for $m,n\le40$. The second, \texttt{recheck.py} (Python standard library), computes $e_m$ directly as the least integer scaling the triangle of $mQ$ to integer sides (it uses the denominator of $x(mQ)$ only to confirm $e_m=D_m/2$ for $m\le60$), counts triangles from Euclid's parametrisation with its own factoring, and finds $T(6e_n^2)=\tau(n)$ for $n\le6$, with the triangles found equal to the scaled $\Delta_m$, $m\mid n$; its counting agrees with a brute force over legs for every $N\le5000$, all of whose areas are multiples of $6$. Eleven planted errors (a count of $\tau(n)+1$, $e_n=D_n$, the triangles taken for all $m\le n$, rank $2$, a wrong primitive prime, and others) are all rejected. For Section~\ref{sec:120}, \texttt{certificate120.gp} checks the curve data of $E'$, the facts used for its group, the primitive divisors of $D_m'$ for $2\le m\le60$ and the four named primes, the height constants, an interval for $\hat h(P'')$, the index lemma for the primitive parts of $D_m'$, $m\le30$, against $D_n'$, $n\le60$, the duplication formula and resultant, $3c_{\rm low}+C<62.45$, the failure of the inequality in Lemma~\ref{lem:prim120}(f) for $6\le m\le10^4$ (the same bounds do not exclude $2\le m\le5$, which the four named primes cover), the tail constants, and $T_{120}(20e_n'^2)=\tau(n)$ for $n\le5$ by divisor pairs. \texttt{recheck120.py} computes $e_m'$ as the least scaling of the triangle of $mQ'$ with its own group law, and counts $T_{120}(20e_n'^2)=\tau(n)$ for $n\le5$ by divisor pairs with its own factoring, and for $n\le3$ also from the parametrisation $d(m^2-k^2,\,2mk+k^2)$; the triangles found are the scaled $\Delta_m'$, $m\mid n$, and the two counts agree for every $K\le20000$. Fifteen further planted errors are rejected.

\section*{Data availability and AI use}
Code and certificates are in the Zenodo record \doi{10.5281/zenodo.25571856} (version~2; version~1 is \doi{10.5281/zenodo.25543176}), identical to the folder \texttt{fermat-equal-area-exact-k} at tag \texttt{fermat-equal-area-exact-k-v2} of \url{https://github.com/jvvk/mathematics}. Prepared with AI assistance.

\end{document}